\documentclass[10pt,letterpaper]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\UU}{\mathbb{U}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cX}{\mathcal{X}}
\newcommand{\cY}{\mathcal{Y}}
\newcommand{\bz}{\mathbf{z}}
\newcommand{\sltwo}{\mathfrak{sl}_2}
\newcommand{\DCF}{\mathrm{DCF}}
\DeclareMathOperator{\RM}{RM}
\DeclareMathOperator{\tp}{tp}
\DeclareMathOperator{\Frac}{Frac}

\theoremstyle{plain}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}

\theoremstyle{remark}

\title[Lascar and Morley ranks in partial differential fields]
{A definable set of Lascar rank one and infinite Morley rank in partial differential fields}
\date{}

\begin{document}

\begin{abstract}
We prove that for every finite number of commuting derivations greater
than three, there is a definable set of Lascar rank one and infinite
Morley rank in a saturated differentially closed field of characteristic
zero. The set lies in the eighth Cartesian power. The complete types of
its points over a countable field of definition are indexed by the
downsets of the set of pairs of nonnegative integers.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:introduction}

\noindent\textbf{Question} (Piotr Kowalski,
\cite[Question~3.7]{Kow26}).
Let $m\geq 2$ and let $\DCF_{0,m}$ be the theory of differentially
closed fields of characteristic zero with $m$ commuting derivations.
If a definable set in $\DCF_{0,m}$ has finite Lascar rank, must it have
finite Morley rank?

\begin{thm}\label{thm:main}
For every $m\geq 4$, in a sufficiently saturated model $\UU$ of
$\DCF_{0,m}$ there is a set $V\subseteq\UU^8$, definable with finitely
many parameters, such that
\[
                         U(V)=1,\qquad \RM(V)\geq\omega.
\]
\end{thm}

Here $\RM$ denotes Morley rank, and $U(V)$ is the supremum of the
Lascar ranks $U(v/A)$ for $v\in V$ and small sets $A$ over which $V$
is defined. Thus the answer to Kowalski's question is negative for every
$m\geq 4$. The cases $m=2$ and $m=3$ are left undecided here.

The idea is to associate to a solution of a system of differential
equations the indices in $\N^2$ at which a pair of spatial derivatives
is nonzero. These indices form a downset, and every downset occurs.
Varying the widths of its rows gives the lower bound on Morley rank.
For Lascar rank we prove that the coordinates retained after deleting
the vanishing pairs are algebraically independent, even when taken
together at finitely many distinct solutions. Differentiating relations
with respect to the coefficients of the equations first separates the
solutions and then gives an action of $\sltwo$ at each active spatial
index. It follows that the realizations of each complete type over the
field of definition form an indiscernible set.

\section{The equations and Morley rank}\label{sec:equations}

Fix $m\geq4$ and a saturated homogeneous model $\UU$ of $\DCF_{0,m}$
with saturation cardinal greater than $\aleph_1$. We use quantifier
elimination and $\omega$-stability for $\DCF_{0,m}$ from
\cite{McG00}. Write $\delta,\epsilon_1,\epsilon_2,\zeta$ for the first
four derivations and put
\[
 P=(\epsilon_1,\epsilon_2,\zeta),\qquad
 C=\bigcap_{\nu=5}^m\ker\delta_\nu,
\]
where $C=\UU$ if $m=4$. All parameters of the equations and all
coordinates of their solutions will lie in $C$. The first four
derivations preserve $C$. All definability, types and ranks are taken
in $\UU$.

Every small extension with four commuting derivations of a small
differential subfield of $C$ embeds in $C$ over that subfield. To see
this, extend the remaining derivations by zero on the extension and
embed the resulting field in an existentially closed differential field.
For the latter embedding, enumerate the finite systems of differential
polynomial equations and inequations over the field and adjoin a
solution of each system that is solvable in an extension of the field
reached at its turn. Take unions at limit stages and repeat the
enumeration over the enlarged field countably many times. A system
over the union solvable in an extension of the union was solvable when
its coefficients had appeared and the system was considered. Hence the
union is existentially closed. By quantifier elimination the identity
on the original base field is a partial elementary map from this model
of $\DCF_{0,m}$ to $\UU$. Saturation gives the required embedding of
the small extension, whose image is killed by the remaining derivations.

We take $0\in\N$. The indices $i,j,\ell$ in the equations range over
$0\leq i\leq4$, $1\leq j\leq2$ and $0\leq\ell\leq3$, respectively.
Choose parameters $s_j,b_{i\ell},c_\ell,d_q$ with $0\leq q\leq6$ such that
\[
 \epsilon_j s_k=\begin{cases}1&j=k,\\0&j\ne k,\end{cases}
 \qquad \delta s_k=\zeta s_k=0,\qquad
 \delta b_{i\ell}=\epsilon_1 b_{i\ell}=\epsilon_2 b_{i\ell}=0,
\]
and such that the family
\[
 s_1,s_2,\quad \zeta^n b_{i\ell}\ (n\in\N),\quad
 \theta c_\ell,\ \theta d_q
\]
is algebraically independent over $\Q$. Here $\theta$ ranges over
all monomials in the first four derivations, including the identity.
Start with indeterminates for this family, let $\zeta$ shift $n$ on the
$b$'s, and let the four derivations shift the corresponding exponents
of $\theta$ on the $c$'s and $d$'s. Together with the prescribed
values on the $s$'s and the zero derivatives of the $b$'s these rules
commute on the generators. The fraction field embeds in $C$ by the
preceding observation. Put
\[
 B=\Q(s_1,s_2,\zeta^n b_{i\ell}\mid n\in\N),\qquad
 K=B(\theta c_\ell,\theta d_q\mid\theta),\qquad
 f_i(T)=\sum_{\ell=0}^3 b_{i\ell}T^\ell .
\]
In particular $K$ is a countable differential field.

\begin{defn}\label{defn:solutions}
For $v=(t,a_0,\ldots,a_4,x,y)\in C^8$ put
\[
 h=\sum_{\ell=0}^3 c_\ell t^\ell+\sum_{i=0}^4d_i a_i+d_5x+d_6y.
\]
When $h\ne0$ and $\delta t=h$, put
\[
 D=h^{-1}\delta,\qquad P^\circ=(W_1,W_2,\nabla),\qquad
 P^\circ_\nu=P_\nu-(P_\nu t)D\quad(1\leq\nu\leq3).
\]
Let $V$ consist of the points satisfying these two conditions and
\begin{equation}\label{eq:system}
 \begin{aligned}
 W_j a_i&=0,\qquad Da_i\ne0,\qquad \nabla a_i=f_i(a_i),\\
 Dx&=y,\qquad
 Dy=a_0x+\sum_{j=1}^2(a_js_j+a_{j+2})W_jx .
 \end{aligned}
\end{equation}
\end{defn}

Clearing powers of $h$ gives a quantifier-free definition of $V$ over
the finite tuple of parameters chosen above. At a point of $V$ we have
$Dt=1$ and $P^\circ_\nu t=0$. Every bracket of two of
$D,W_1,W_2,\nabla$ is a multiple of $D$, since the original derivations
commute and $[D,P_\nu]=-P_\nu(h^{-1})\delta$. Applying the bracket
to $t$ shows that this multiple is zero.

\begin{defn}\label{defn:coordinates}
For $\gamma\in\N^3$, $\alpha\in\N^2$ and $n,k\in\N$ write
\[
 \begin{aligned}
 H_\gamma&=P^\gamma t,& A_{i,n}&=D^na_i,\\
 X_{\alpha,k}&=\nabla^kW^\alpha x,&
 Y_{\alpha,k}&=\nabla^kW^\alpha y,
 \end{aligned}
\]
where $P^\gamma=\epsilon_1^{\gamma_1}\epsilon_2^{\gamma_2}\zeta^{\gamma_3}$
and $W^\alpha=W_1^{\alpha_1}W_2^{\alpha_2}$.
Write $X_\alpha=X_{\alpha,0}$ and $Y_\alpha=Y_{\alpha,0}$.
The set of active indices is
\[
 S(v)=\{\alpha\in\N^2\mid (X_\alpha,Y_\alpha)\ne(0,0)\}.
\]
The basic coordinates of $v$ are $t$, all $A_{i,n}$, and all
$X_{\alpha,k},Y_{\alpha,k}$ with $\alpha\in S(v)$. The coordinates
of $v$ comprise the basic coordinates and the $H_\gamma$ with
$\gamma\ne0$.
\end{defn}

\begin{prop}\label{prop:downsets}
The set $S(v)$ is a downset in the product order on $\N^2$.
The coordinates of $v$ generate $K\langle v\rangle$ as a field over
$K$. Every downset, including the empty set, occurs at infinitely many
points whose coordinates taken together are algebraically independent
over $K$. Moreover, for every $n\in\N$ the definable set
\[
                    E_n=\{v\in V\mid (0,n)\notin S(v)\}
\]
has Morley rank at least $n$.
\end{prop}

\begin{proof}
Let $e_j$ and $\rho_\nu$ denote the unit multi-indices in $\N^2$ and
$\N^3$, respectively. Applying $W_j$ to a vanishing pair gives a
vanishing pair at $\alpha+e_j$. Hence $S(v)$ is a downset, and all
the $X_{\alpha,k},Y_{\alpha,k}$ at an inactive index vanish.

On $B$ the derivations $D,W_1,W_2,\nabla$ act as
$0,\epsilon_1,\epsilon_2,\zeta$, respectively. On the $A$'s their
rules are
\[
 DA_{i,n}=A_{i,n+1},\qquad W_jA_{i,n}=0,\qquad
 \nabla A_{i,n}=D^nf_i(a_i).
\]
The last expression is a polynomial over $\Q[b_{i\ell}\mid\ell]$
in the $A_{i,q}$ with $q\leq n$. On both $X$ and $Y$, the derivation
$W_j$ shifts $\alpha$ by $e_j$ and $\nabla$ shifts $k$ by one. The
remaining rules are
\begin{equation}\label{eq:spatial}
 \begin{aligned}
 DX_{\alpha,k}&=Y_{\alpha,k},\qquad
 DY_{\alpha,k}=\nabla^k R_\alpha,\\
 R_\alpha&=(a_0+\alpha_1a_1+\alpha_2a_2)X_\alpha
          +\sum_{j=1}^2(a_js_j+a_{j+2})X_{\alpha+e_j}.
 \end{aligned}
\end{equation}
In fact, in applying $W^\alpha$ to $a_js_jW_jx$, the terms in
which a derivative hits $s_j$ contribute $\alpha_j a_jX_\alpha$.
The other term is $a_js_jX_{\alpha+e_j}$. Commutation with $\nabla$
gives \eqref{eq:spatial} for every $k$.

Thus the ring generated over $B$ by the basic coordinates is preserved
by $D,W_1,W_2,\nabla$. For $z$ in this ring the ambient rules are
\begin{equation}\label{eq:ambient}
 \begin{aligned}
 P_\nu z&=P^\circ_\nu z+H_{\rho_\nu}Dz,&
 P_\nu H_\gamma&=H_{\gamma+\rho_\nu},\\
 \delta z&=hDz,&
 \delta H_\gamma&=P^\gamma h .
 \end{aligned}
\end{equation}
Here $H_0=t$. The ring generated over $K$ by all the coordinates
is first seen to be preserved by the $P_\nu$, and then by $\delta$
since it contains $h$. Its fraction field contains $v$, and every
coordinate belongs to $K\langle v\rangle$. This proves the assertion
about field generation.

Conversely, fix a downset $S$. Take independent variables over $B$
for the basic coordinates with $\alpha\in S$, writing $a_i=A_{i,0}$,
$x=X_{0,0}$ and $y=Y_{0,0}$. Set the pairs outside $S$ equal to zero,
also when $S$ is empty. On the rational function field $F_0$ in these
variables impose the rules just given for $D,W_1,W_2,\nabla$, including
$Dt=1$ and $P^\circ_\nu t=0$. In defining $\nabla A_{i,n}$ we compute
$D^nf_i(a_i)$ by the shift on the $A$'s. This defines $\nabla$ before
it is used in \eqref{eq:spatial}. Outside $S$ the two successors
of $\alpha$ are also outside $S$, so $R_\alpha=0$ and all the rules
hold there.

These four derivations commute on $B$ and $t$. On the $A$'s the
$W_j$ kill the polynomials $D^nf_i(a_i)$, and applying $D$ to such
a polynomial gives $D^{n+1}f_i(a_i)$. On the spatial variables the
three shifts commute. Commuting $D$ with a shift on $X$ gives the
corresponding shift on $Y$ in both orders. On $Y_{\alpha,k}$ the two
orders for $D$ and $\nabla$ give $\nabla^{k+1}R_\alpha$. Finally,
differentiating $R_\alpha$ by $W_j$ contributes the additional term
$a_jX_{\alpha+e_j}$ from $s_j$, so that
$W_jR_\alpha=R_{\alpha+e_j}$. This gives commutation of $D$ with
$W_j$ on $Y_{\alpha,k}$ as well.

Take the same variables independent over $K$ and adjoin independent
$H_\gamma$ for $\gamma\ne0$. On this rational function field define
the $P_\nu$ by \eqref{eq:ambient} on $F_0$ and the $H$'s, extending
their action on $K$. The prescriptions agree on $B$ since $D$ kills
$B$ and $P^\circ_\nu|_B=P_\nu|_B$. They extend to the compositum
since $F_0$ and $K$ are linearly disjoint over $B$. On $t$ they give
$P_\nu t=H_{\rho_\nu}$. For $z\in F_0$ the expression
\[
 P_\mu P_\nu z
 =P^\circ_\mu P^\circ_\nu z
  +H_{\rho_\mu}DP^\circ_\nu z+H_{\rho_\nu}P^\circ_\mu Dz
  +H_{\rho_\mu+\rho_\nu}Dz+H_{\rho_\mu}H_{\rho_\nu}D^2z
\]
is symmetric in $\mu,\nu$. The $P_\nu$ commute on $K$ and on the
$H$'s by construction. We can therefore define $\delta$ by the
second line of \eqref{eq:ambient} and its given action on $K$, again
with agreement on $B$. The rule for $\delta H_\gamma$ holds also at
$\gamma=0$, and gives commutation with $P_\nu$ on every $H_\gamma$.
On $F_0$ both $\delta P_\nu z$ and $P_\nu\delta z$ equal
\[
               hDP^\circ_\nu z+(P_\nu h)Dz+H_{\rho_\nu}hD^2z .
\]
This gives a differential field extension of $K$.

The polynomial $h$ in the independent variables has nonzero constant
term $c_0$. The normalized derivations of Definition~\ref{defn:solutions}
restrict on $F_0$ to the prescribed ones. Hence \eqref{eq:system}
holds, with $Da_i=A_{i,1}\ne0$, and the coordinates of the resulting
point are exactly the chosen variables. Its active indices are $S$.
Taking countably many disjoint copies of the variables over $K$ gives
the same construction on their joint rational function field, since
commutation was checked on each set of generators over $K$. Embedding
this field in $C$ gives the asserted points.

For the rank calculation let $w_j(v)$ be the width of row $j$ of
$S(v)$, possibly infinite. The rows are initial segments of $\N$ with
nonincreasing widths. For finite $k$, the condition $w_j=k$ says that
$(k,j)$ is inactive and, if $k>0$, that $(k-1,j)$ is active. These
conditions are definable over $K$ by the derivative formulas. In $E_n$
all rows from $n$ on are empty. For $0\leq r\leq n$, prescribe any
finite widths $k_r\geq\cdots\geq k_{n-1}$ for rows $r,\ldots,n-1$
in $E_n$. The resulting set has rank at least $r$, by induction on
$r$. For $r=0$ the specified finite downset occurs. Given the widths
from row $r+1$ on, each choice of a finite width for row $r$ at least
$k_{r+1}$, or at least zero if $r+1=n$, gives a definable subset of
rank at least $r$. These infinitely many subsets are pairwise
disjoint. This proves the successor assertion, and $r=n$ gives
$\RM(E_n)\geq n$.
\end{proof}

\section{Descent along the time equation}\label{sec:descent}

We first remove the coefficients $c_\ell,d_q$ from the relations
among the coordinates of distinct points. The following descent
argument will also be used for the $b_{i\ell}$ and the $A_{i,n}$.

\begin{lem}[Descent of relations]\label{lem:descent}
Let $L=\bigcup_{M\geq-1}L_M$ be a tower of fields of characteristic
zero with $L_M=L_{M-1}(\Theta_M)$ for $M\geq0$, where the successive
families of generators are jointly algebraically independent over
$L_{-1}$. Let $Z$ be a family in an extension of $L$. Assume that
for a finite family $\Delta$ of commuting derivations of $L(Z)$
preserving each $L_M$ for $M\geq0$ and a fixed finite tuple $w$,
\[
                 L_M(Z)=L_M\langle w\rangle_\Delta
                 \qquad(M\geq0).
\]
For each $M\geq0$ assume that $\Theta_M$ is partitioned into groups
$\Theta_{M,\lambda}$ with derivations $\partial_\lambda$ of $L(Z)$
such that
\[
 \partial_\lambda L_{M-1}\subseteq L_M,\qquad
 \partial_\lambda Z\subseteq L_M[Z],\qquad
 \partial_\lambda(\Theta_M\setminus\Theta_{M,\lambda})\subseteq L_M,
\]
and the $\partial_\lambda\theta$ for $\theta\in\Theta_{M,\lambda}$
are distinct members of $\Theta_{M+1}$. Then $L_{-1}(Z)$ and $L$ are
linearly disjoint over $L_{-1}$.
\end{lem}

\begin{proof}
Let $I$ be the kernel of evaluation at $w$ in the differential
polynomial ring $L\{T\}_\Delta$. By the Ritt--Raudenbush basis theorem
\cite[Chapter~III, \S~4]{Kol73}, this prime differential ideal is
generated as a radical differential ideal by finitely many elements.
Choose $M\geq0$ containing their coefficients in $L_M$, and put
$I_M=I\cap L_M\{T\}_\Delta$. The extension of $I_M$ to $L\{T\}_\Delta$
is a differential ideal. It is prime since $L/L_M$ is purely
transcendental, so the quotient is a localization of a polynomial
ring over the domain $L_M\{T\}_\Delta/I_M$. It contains the chosen
generators and hence equals $I$. The resulting injection of the
scalar extension of $L_M\{T\}_\Delta/I_M$ into $L\{T\}_\Delta/I$
gives linear disjointness of $L_M(Z)$ and $L$ over $L_M$ on passing
to fraction fields. For finite $Z$ we may use the zero derivation and
$w=Z$ in this argument.

Suppose that disjointness holds at $M\geq0$. Choose a basis
$\Lambda$ of $L_M[Z]$ over $L_M$ consisting of monomials in $Z$.
Write any monomial $m$ as a finite sum $m=\sum_{\mu\in\Lambda}c_\mu\mu$.
Applying $\partial_\lambda$ gives
\[
 \sum_\mu(\partial_\lambda c_\mu)\mu
       =\partial_\lambda m-\sum_\mu c_\mu\partial_\lambda\mu
       \in L_M[Z].
\]
In $\partial_\lambda c_\mu$ the terms outside $L_M$ are accounted for
by
$\sum_{\theta\in\Theta_{M,\lambda}}
(\partial c_\mu/\partial\theta)\partial_\lambda\theta$.
The next-layer variables are algebraically independent over $L_M(Z)$
by disjointness. Comparing their coefficients gives
$\sum_\mu(\partial c_\mu/\partial\theta)\mu=0$ for every $\theta$
in the group. Independence of $\Lambda$ over $L_M$ makes each partial
derivative zero. Doing this for all groups gives $c_\mu\in L_{M-1}$
by characteristic zero. Thus $\Lambda$ spans $L_{M-1}[Z]$ over
$L_{M-1}$ and remains independent over $L$. Localizing gives
disjointness at $M-1$. Descending to $-1$ proves the lemma.
\end{proof}

We will use two elementary calculations on rings of actual elements.
If $\Theta$ is algebraically independent over $k(Z)$ and a derivation
$\partial$ preserves $k$ and maps $Z$ into $k[Z][\Theta]$, write
$\partial f=\sum_\mu\mu\partial_\mu f$ for $f\in k[Z]$, with $\mu$
ranging over monomials in $\Theta$. Uniqueness of the coefficients
and the Leibniz rule give derivations $\partial_\mu$ of $k[Z]$.
The constant coefficient agrees with $\partial$ on $k$, and the
others kill $k$.

Also, if derivations of $k[z_1,\ldots,z_d]$ into an overfield $F$
kill $k$ and their vectors of values on the $z_j$ span $F^d$ over
$F$, the $z_j$ are algebraically independent over $k$. Otherwise,
differentiating a nonzero polynomial relation of least total degree
shows that all its partial derivatives vanish at the tuple. Minimality
makes them zero polynomials, which is impossible for a nonconstant
polynomial in characteristic zero. We may take $F$-linear combinations
of the derivations in this test.

Fix pairwise distinct points $v_1,\ldots,v_N$ of $V$ for the rest
of the independence argument. A subscript $p$ indicates the point
$v_p$, and $D$ on its coordinates denotes its normalized derivation.
Let $Z^\circ$ be the family of basic coordinates of all these points,
$Z$ the family of all their coordinates, and $F=B(Z^\circ)$.

\begin{prop}\label{prop:time}
The fields $B(Z)$ and $K$ are linearly disjoint over $B$.
The elements $t_1,\ldots,t_N$ are pairwise distinct.
\end{prop}

\begin{proof}
We first show that $\epsilon_1 t\ne0$ at every point of $V$.
Let $K^-$ be the differential field generated by the parameters other
than $c_0$. All derivatives of $c_0$ in the first four derivations
are algebraically independent over $K^-$. Suppose that
$\epsilon_1t=0$. Then $\epsilon_1a_i=0$ for all $i$ by $W_1a_i=0$.
Substituting $h=\delta t$ and expanding $W_jx$ gives
\[
 \delta x=(\delta t)y,\qquad
 \delta y=(\delta t)\left(a_0x+
 \sum_{j=1}^2(a_js_j+a_{j+2})
               \big(\epsilon_jx-(\epsilon_jt)y\big)\right).
\]
Every derivative of $x,y$ of total order at most $n$ belongs to the
field over $K^-$ generated by the jets of $t,a_0,\ldots,a_4$ through
order $n$ involving no $\epsilon_1$ and the jets of $x,y$ through
order $n$ involving no $\delta$. To prove this, induct on the
$\delta$-order at fixed cutoff $n$. Order zero is included among the
generators. For a derivative involving $\delta$, apply a differential
monomial of order at most $n-1$ to the displayed equations. Every
derivative of $x,y$ on the right has lower $\delta$-order than the
one being computed and total order at most $n$. The derivatives of
$t,a_i$ have order at most $n$, and those involving $\epsilon_1$
vanish.

Solving $\delta t=h$ for $c_0$ now puts all its derivatives through
order $n$ in the field just described with cutoff $n+1$. That field
has at most $8\binom{n+4}{3}$ generators over $K^-$. The
$\binom{n+4}{4}$ independent derivatives of $c_0$ exceed this bound
for large $n$, a contradiction.

Put $K_{-1}=B$ and let $K_M$ be generated over $B$ by the
$\delta^qP^\gamma c_\ell,\delta^qP^\gamma d_i$ with $0\leq q\leq M$,
$\gamma\in\N^3$, and all indices of the respective parameters.
For $M\geq0$ the field $K_M(Z)$ is generated as a differential field
for the transverse triple $P$ by the finite tuple of the $v_p$ over
$K_M$. In one direction \eqref{eq:ambient} gives closure under $P$.
For the other direction, the $H$'s are transverse derivatives of $t$,
and $W_1 A_{i,n}=0$ gives
\[
                         A_{i,n+1}=\frac{\epsilon_1 A_{i,n}}{\epsilon_1t}.
\]
Given all $X_\alpha,Y_\alpha$ at spatial order $|\alpha|$, first
compute $X_{\alpha+e_j}=\epsilon_jX_\alpha-(\epsilon_jt)Y_\alpha$.
This gives $R_\alpha$, and hence
$Y_{\alpha+e_j}=\epsilon_jY_\alpha-(\epsilon_jt)R_\alpha$.
Induction on spatial order recovers all pairs at $k=0$. Given all
pairs through $k$, use
\[
 \begin{aligned}
 X_{\alpha,k+1}&=\zeta X_{\alpha,k}-(\zeta t)Y_{\alpha,k},\\
 Y_{\alpha,k+1}&=\zeta Y_{\alpha,k}-(\zeta t)\nabla^kR_\alpha .
 \end{aligned}
\]
The expression $\nabla^kR_\alpha$ is a polynomial over $B$ in the
$a_i$ and the $X_{\beta,l}$ with $l\leq k$, by \eqref{eq:system}.
This proves the assertion about transverse generation.

Apply Lemma~\ref{lem:descent} with $L_M=K_M$, $\Delta=P$ and the
single group of all parameter derivatives of $\delta$-order $M$.
The derivation $\delta$ sends these to distinct variables at order
$M+1$ and sends $K_{M-1}$ into $K_M$. Moreover
$\delta Z\subseteq K_0[Z]$ by \eqref{eq:ambient}, since $K_0[Z]$
contains every $h_p$ and is closed under $P$. The lemma gives the
required disjointness.

Consequently the $P^\gamma c_\ell,P^\gamma d_i$ are algebraically
independent over $B(Z)$. If $t_p=t_q$, then $h_p=h_q$ by applying
$\delta$. Comparing the coefficients of $d_0,\ldots,d_6$ gives
equality of the five $a$'s and of $x,y$ at the two points. Thus
$v_p=v_q$, proving the last assertion.
\end{proof}

\section{Polynomial actions on the time derivatives}\label{sec:actions}

The cubic terms in the two equations for $t$ and $a_i$ allow us to
obtain polynomial actions of arbitrary degree. We first use the
coefficients of the time equation to separate the points.

\begin{lem}\label{lem:time-actions}
The $H_{p,\gamma}$ with $\gamma\ne0$ are algebraically independent
over $F$. There are commuting derivations
$D_1,\ldots,D_N,W_1,W_2,\nabla$ of $F$ with the following actions.
Each $D_p$ kills $B$ and the basic coordinates of the other points,
and acts by $D$ on the basic coordinates of $v_p$. The three remaining
derivations act on $B$ by $P$ and on each point's basic coordinates
by its own $P^\circ$.
\end{lem}

\begin{proof}
By Proposition~\ref{prop:time} we can take coefficients of the
$P^\eta c_\ell,P^\eta d_i$ in the action of $\delta$ on $B[Z]$.
In fact $P$ preserves $B[Z]$ by \eqref{eq:ambient}, and the expressions
$h_pDz$ and $P^\gamma h_p$ are polynomial in these parameter derivatives
over $B[Z]$. For $f=T^\ell$, $0\leq\ell\leq3$, let $\Phi_{f,\eta}$
be the coefficient derivation for $P^\eta c_\ell$. It kills $B$.
Introduce three formal variables $u=(u_1,u_2,u_3)$ and write
\[
              H_p(u)=\sum_{\gamma\in\N^3}
                          H_{p,\gamma}\frac{u^\gamma}{\gamma!}.
\]
Here $\gamma!=\gamma_1!\gamma_2!\gamma_3!$. The product rule for $P$
makes $w\mapsto\sum_\gamma P^\gamma w\,u^\gamma/\gamma!$
multiplicative. Since $\delta H_{p,\gamma}=P^\gamma h_p$, taking
the indicated coefficient in the Taylor series of $c_\ell t_p^\ell$
gives
\begin{equation}\label{eq:time-action}
 \Phi_{f,\eta}H_p(u)=\frac{u^\eta}{\eta!}f(H_p(u)),\qquad
 \Phi_{f,\eta}z=
 \begin{cases}
 f(t_p)Dz&\eta=0,\\
 0&\eta\ne0
 \end{cases}
\end{equation}
for each basic coordinate $z$ of $v_p$. The second formula follows
from $\delta z=h_pDz$.

The formal chain rule shows that
$[\Phi_{f,0},\Phi_{g,\eta}]$ acts on $H_p(u)$ by
$u^\eta(fg'-gf')(H_p(u))/\eta!$. On the basic ring of $v_p$, the
bracket at $\eta=0$ is the bracket of $f(t_p)D$ and $g(t_p)D$.
For $\eta\ne0$ it vanishes there since $\Phi_{g,\eta}$ kills that
ring. Thus the bracket satisfies \eqref{eq:time-action} for
$fg'-gf'$ at index $\eta$. Taking $f=T^2$ and $g=T^q$ gives
$(q-2)T^{q+1}$ for $q\geq3$. Starting with the cubics and taking
rational linear combinations gives \eqref{eq:time-action} for every
$f\in\Q[T]$ and every $\eta$.

For $|\eta|=r>0$ the derivation kills $F$ and all $H_{p,\gamma}$ of
order less than $r$. At order $r$ its value is zero unless
$\gamma=\eta$, in which case it is $f(t_p)$. The $t_p$ are distinct
by Proposition~\ref{prop:time}. Lagrange interpolation at these
points, using linear combinations of the actions for
$1,T,\ldots,T^{N-1}$, gives the coordinate vectors of values at
order $r$. The full rank test of Section~\ref{sec:descent} gives
independence at order $r$ over the field of lower orders and $F$.
Induction proves the first assertion.

At index zero the same interpolation on the restrictions to
$B[Z^\circ]$ gives derivations $D_p$ of its fraction field $F$
with the stated actions. In particular $D_pt_q$ is one for $q=p$
and zero otherwise. The derivations
\[
                  P_\nu-\sum_{p=1}^N H_{p,\rho_\nu}D_p
                  \quad(1\leq\nu\leq3)
\]
initially map $F$ into $B(Z)$. By \eqref{eq:ambient} their values
on $B$ and the basic coordinates belong to $F$ and are exactly the
required simultaneous actions of $W_1,W_2,\nabla$. To check
commutation, restrict to the ring generated over $B$ by the basic
coordinates of $v_q$. This ring is preserved by all the derivations.
There $D_p$ is zero for $p\ne q$, while $D_q,W_1,W_2,\nabla$ act by
the four commuting normalized derivations of $v_q$. These rings
generate $F$ as a field.
\end{proof}

\begin{lem}\label{lem:coefficient-jets}
The $t_p$ and the $A_{p,i,n}$ for all $p,i,n$ are jointly
algebraically independent over $B$.
\end{lem}

\begin{proof}
Fix $n$ and let $Z_n$ consist of all $t_p$ and all $A_{p,i,q}$ with
$q\leq n$. Put $B_{-1}=\Q(s_1,s_2)$ and
$B_M=B_{-1}(\zeta^k b_{i\ell}\mid k\leq M)$.
Use Lemma~\ref{lem:descent} for the finite tuple $Z_n$ with the zero
derivation for $\Delta$. The single group at level $M$ consists of
the $\zeta^M b_{i\ell}$, and the descending derivation is the
simultaneous $\nabla$ of Lemma~\ref{lem:time-actions}. It agrees
with $\zeta$ on $B$, kills the $t_p$, and sends $A_{p,i,q}$ to
$D_p^q f_i(a_{p,i})\in B_0[Z_n]$. Thus $B_{-1}(Z_n)$ and $B$ are
linearly disjoint over $B_{-1}$.

Taking the coefficient of $b_{i\ell}$ in $\nabla$ gives a derivation
$T_{i,f}$ of $B_{-1}[Z_n]$ for $f=T^\ell$. It kills $B_{-1}$, all
$t_p$ and the $A$'s of indices different from $i$. Its value on
$A_{p,i,q}$ is $D_p^q f(a_{p,i})$. In a single formal variable $u$,
put
\[
 \cA_{p,i}(u)=\sum_{q=0}^n A_{p,i,q}\frac{u^q}{q!}
                    \pmod {u^{n+1}}.
\]
Multiplicativity of the truncated Taylor map for $D_p$ gives
$T_{i,f}\cA_{p,i}(u)=f(\cA_{p,i}(u))$ modulo $u^{n+1}$.
The chain rule gives the bracket $T_{i,fg'-gf'}$ from $T_{i,f}$
and $T_{i,g}$. The calculation with $T^2,T^q$ in the proof of
Lemma~\ref{lem:time-actions} therefore gives $T_{i,f}$ for all
$f\in\Q[T]$.

For fixed $i$ the elements $a_{p,i}$ are pairwise distinct, since
$D_pa_{p,i}\ne0$ and $D_pa_{q,i}=0$ for $q\ne p$. The $F$-span
of the value vectors of the actions for the rational monomials
consists, in Taylor coordinates, of the vectors
\[
             \big(g(\cA_{p,i}(u))\bmod u^{n+1}\big)_{p=1}^N,
                         \qquad g\in F[T].
\]
Here the coefficients of $g$ multiply the derivations after their
values have been computed. No derivative is applied to an
interpolation coefficient. The ideals $(T-a_{p,i})^{n+1}$ are
pairwise coprime in $F[T]$. Hence Hermite interpolation prescribes
the residues of $g$ at all the $a_{p,i}$ independently. Substitution
of $\cA_{p,i}(u)-a_{p,i}$ for $T-a_{p,i}$ identifies each residue
space with $F[u]/(u^{n+1})$, since the linear coefficient is
$D_pa_{p,i}\ne0$ when $n>0$. For $n=0$ this is evaluation.
Thus the value vectors span all coordinates of the $A$'s of index
$i$ through order $n$.

Taking all $i$ gives independent coordinate actions on the $A$'s
that kill the $t_p$. Adjoining the $D_p$, whose matrix on the $t_q$
is the identity, gives a block triangular matrix of full rank.
The independence test gives algebraic independence of $Z_n$ over
$B_{-1}$, and disjointness gives it over $B$. Letting $n$ vary
proves the lemma.
\end{proof}

\section{The spatial derivatives}\label{sec:spatial}

The coefficients of the spatial equation will give separate
derivations on each active pair. We keep all spatial indices until
the interpolation that separates them.

\begin{prop}\label{prop:independence}
The coordinates of the pairwise distinct points $v_1,\ldots,v_N$
are jointly algebraically independent over $K$.
\end{prop}

\begin{proof}
Put $B_t=B(t_1,\ldots,t_N)$ and let $L$ be the field generated over
$B_t$ by all the $A_{p,i,n}$. Denote the family of active spatial
coordinates $X_{p,\alpha,k},Y_{p,\alpha,k}$ by $Z'$, so
$F=L(Z')$. Define polynomials $g_{i,l}\in B[T]$ by
\[
             g_{i,0}=T,\qquad
             g_{i,l+1}=\zeta g_{i,l}+f_i g_{i,l}' ,
\]
where $\zeta$ acts on the coefficients. Then
$\nabla^l a_{p,i}=g_{i,l}(a_{p,i})$. The degree of $g_{i,l}$ is
$2l+1$ and its leading coefficient is
$1\cdot3\cdots(2l-1)b_{i3}^l$, with the empty product equal to one.
In fact $\zeta$ does not raise degree, while multiplication of the
derivative by the cubic raises it by two and multiplies the leading
coefficient by $(2l+1)b_{i3}$ at the next step.

We first show that $B_t(Z')$ and $L$ are linearly disjoint over $B_t$.
Let $L_{-1}=B_t$ and
$L_M=B_t(A_{p,i,n}\mid n\leq M)$. These fields are preserved by
$W_1,W_2,\nabla$ by the rules for the $A$'s. For these three
commuting derivations $L_M(Z')$ is the differential field generated
over $L_M$ by the finite tuple of all $x_p,y_p$, since their
successive derivatives are exactly the spatial coordinates, with
zeros at the inactive indices. The layers of $L$ are independent
by Lemma~\ref{lem:coefficient-jets}. At level $M$ group the variables
as $\{A_{p,i,M}\mid 0\leq i\leq4\}$ for each $p$ and use $D_p$ on
this group. It shifts its members to order $M+1$ and kills the other
groups. Also $D_pL_{M-1}\subseteq L_M$, including at $M=0$ since
$D_pB_t\subseteq B_t$. By \eqref{eq:spatial} and the formulas for
$g_{i,l}$,
\[
                  D_pZ'\subseteq B[a_{p,0},\ldots,a_{p,4}][Z'].
\]
Lemma~\ref{lem:descent} gives the claimed disjointness.

Fix $p$ and $r\geq0$. Let $R$ be the ring generated over $B_t$ by
the members of $Z'$ with $k\leq r$, for all points and all active
indices. Suppress $p$ in the following families in $R[u]/(u^{r+1})$,
\[
 \cX_\alpha=\sum_{k=0}^r X_{p,\alpha,k}\frac{u^k}{k!},
 \qquad
 \cY_\alpha=\sum_{k=0}^r Y_{p,\alpha,k}\frac{u^k}{k!}.
\]
The families are zero at inactive indices. For a family $X$ put
\[
 (L_0X)_\alpha=X_\alpha,\qquad
 (L_jX)_\alpha=\alpha_jX_\alpha+s_jX_{\alpha+e_j},\qquad
 (L_{j+2}X)_\alpha=X_{\alpha+e_j}\quad(j=1,2).
\]
Since $\nabla s_j=0$, the product rule applied to
\eqref{eq:spatial} gives
\begin{equation}\label{eq:spatial-series}
 D_p\cX=\cY,\qquad
 D_p\cY=\sum_{i=0}^4\sum_{l=0}^r
             \frac{g_{i,l}(a_{p,i})}{l!}\,u^l L_i\cX .
\end{equation}
In the coefficient of $u^k/k!$, the term of index $l$ contributes
$\binom{k}{l}g_{i,l}(a_{p,i})$ times the corresponding spatial
expression at $k-l$. Thus $D_p$ maps $R$ into
$R[a_{p,0},\ldots,a_{p,4}]$ without increasing the cutoff $r$.

By disjointness and Lemma~\ref{lem:coefficient-jets}, the five
$a_{p,i}$ are algebraically independent over $\Frac R$. The
polynomials
\[
                 1,\qquad \frac{g_{i,l}(a_{p,i})}{l!}
                    \quad(0\leq i\leq4,\ 0\leq l\leq r)
\]
are linearly independent over $B$. For a fixed $i$ the positive
degrees are distinct, and for different $i$ the variables are
different. Comparing the highest powers of each variable leaves
only the constant term. We may therefore take coefficients in this
family by a linear change among the monomial coefficient derivations
of $D_p$ on $R$. More explicitly, \eqref{eq:spatial-series} and
the product rule put $D_pR$ in the $R$-span of the displayed family,
and uniqueness of expansion gives a derivation for each coefficient.

The coefficient $N_{i,l}$ of $g_{i,l}(a_{p,i})/l!$ kills $B_t$ and
$\cX$, and sends $\cY$ to $u^l L_i\cX$. The coefficient $T_p$ of
$1$ acts as $\partial/\partial t_p$ on $B_t$, sends $\cX$ to $\cY$
and kills $\cY$. In particular, if $\Delta_1$ is the constant
monomial coefficient of $D_p$, then
\[
              T_p=\Delta_1-\sum_{i=0}^4\sum_{l=0}^r
                                  \frac{g_{i,l}(0)}{l!}N_{i,l}.
\]
All these derivations kill the spatial coordinates of the other
points. Subtracting $s_jN_{j+2,l}$ from $N_{j,l}$ cancels the
spatial shift. With $M_{0,l}=N_{0,l}$,
$M_{j,l}=N_{j,l}-s_jN_{j+2,l}$ and $\alpha_0=1$, we obtain
\[
             M_{i,l}\cX_\alpha=0,\qquad
             M_{i,l}\cY_\alpha=\alpha_i u^l\cX_\alpha
                     \quad(i=0,1,2).
\]

To separate the indices, put
$\mathcal{W}=\Q[\lambda_1,\lambda_2,u]/(u^{r+1})$ and
$\bz_\alpha=(\cX_\alpha,\cY_\alpha)^{\mathsf t}$. For
$A\in\sltwo(\Q)$ and $\psi\in\mathcal{W}$ write $\cD(A,\psi)$
for a derivation of $R$, when it exists, killing $B_t$ and the
spatial coordinates of the other points, and acting by
\[
             \cD(A,\psi)\bz_\alpha
                    =\psi(\alpha_1,\alpha_2,u)A\bz_\alpha .
\]
Derivations act coefficientwise on the series. Let $E_+,E_-$ send a
column $(X,Y)^{\mathsf t}$ to $(Y,0)^{\mathsf t}$ and
$(0,X)^{\mathsf t}$, respectively, and put
$J=[E_+,E_-]=\operatorname{diag}(1,-1)$. The $M_{i,l}$ give the
actions of $E_-$ with weights $u^l,\lambda_1u^l,\lambda_2u^l$.
The action of $T_p$ on the columns is $E_+$.

The matrix order in the bracket is reversed. In fact, suppressing
evaluation of the weights at $\alpha$, we get
\begin{equation}\label{eq:brackets}
 \begin{aligned}
 \relax [\cD(A,\psi),\cD(A',\psi')]\bz_\alpha
      &=\psi\psi'(A'A-AA')\bz_\alpha,\\
 [T_p,\cD(A,\psi)]\bz_\alpha
      &=\psi(AE_+-E_+A)\bz_\alpha .
 \end{aligned}
\end{equation}
For the first identity, differentiating $\psi'A'\bz_\alpha$ by
$\cD(A,\psi)$ gives $\psi'A'\psi A\bz_\alpha$, since the evaluated
weights have rational coefficients. The same calculation gives the
second identity. Its bracket kills $B_t$ since $T_p$ preserves $B_t$
and $\cD(A,\psi)$ kills it. Thus the action of $T_p$ on $t_p$ does
not enter either bracket on the columns.

Since $[E_-,E_+]=-J$ and $[J,E_+]=2E_+$, the second line of
\eqref{eq:brackets} gives all three matrix actions at each of the
initial weights. The matrices $E_+,E_-,J$ span $\sltwo(\Q)$ and
are themselves scalar multiples of brackets, using also
$[J,E_-]=-2E_-$. The first line of \eqref{eq:brackets} therefore
gives all three actions at a product of two weights whenever they
exist at both factors. The initial weights generate $\mathcal{W}$,
so $\cD(A,\psi)$ exists for every $A\in\sltwo(\Q)$ and
$\psi\in\mathcal{W}$.

Consider now any finite set of pairs $(q,\alpha)$ with
$\alpha\in S(v_q)$ and all their spatial coordinates through order
$r$. For a selected $(p,\beta)$ choose
$\phi\in\Q[\lambda_1,\lambda_2]$ equal to one at $\beta$ and zero
at the other selected indices belonging to $p$. Such a polynomial
is obtained by multiplying, for each other index, a normalized
linear factor in a coordinate where it differs from $\beta$.
On the ring generated by the selected coordinates over $B_t$, the
action $\cD(A,\phi u^l)$ at $p$ kills all other selected pairs.
Writing $z_k=(X_{p,\beta,k},Y_{p,\beta,k})^{\mathsf t}$, its value
on $z_k$ is
\[
                  \begin{cases}
                  \dfrac{k!}{(k-l)!}Az_{k-l}&k\geq l,\\[4pt]
                  0&k<l.
                  \end{cases}
\]
As $\beta$ is active, $z_0=(X,Y)^{\mathsf t}\ne0$. The vectors
$(Y,0)^{\mathsf t},(0,X)^{\mathsf t},(X,-Y)^{\mathsf t}$ span
$F^2$, including when precisely one of $X,Y$ vanishes. Thus we can
choose two matrix actions at each $l$ whose values on $z_l$ are
independent. They vanish on $z_k$ for $k<l$, so the matrix of values
is block triangular with invertible diagonal blocks. Taking all
selected pairs gives full rank. The independence test of
Section~\ref{sec:descent} proves algebraic independence over $B_t$
of the selected coordinates. Since the selection and $r$ were
arbitrary, $Z'$ is algebraically independent over $B_t$.

The disjointness proved at the start of the proof gives independence
of $Z'$ over $L$. Lemma~\ref{lem:coefficient-jets} now gives
independence of $Z^\circ$ over $B$. Adjoining the remaining $H$'s
preserves independence by Lemma~\ref{lem:time-actions}. Finally
Proposition~\ref{prop:time} gives independence of $Z$ over $K$.
\end{proof}

\section{Types and Lascar rank}\label{sec:rank}

We pass from the independence of coordinates to complete types in
the ambient language.

\begin{cor}\label{cor:types}
Let $(v_1,\ldots,v_N)$ and $(v'_1,\ldots,v'_N)$ be tuples of points
of $V$, with the points in each tuple pairwise distinct. If
$S(v_p)=S(v'_p)$ for every $p$, the tuples have the same complete
type over $K$.
\end{cor}

\begin{proof}
By Propositions~\ref{prop:downsets} and \ref{prop:independence},
matching corresponding coordinates gives a field isomorphism over
$K$ between the differential fields generated by the two tuples.
The active indices agree, so the zero pairs outside them agree as
well. The rules for the basic coordinates, \eqref{eq:spatial} and
\eqref{eq:ambient} show that the isomorphism commutes with the first
four derivations. The remaining derivations are zero on both fields.
Quantifier elimination in $\DCF_{0,m}$ \cite{McG00} gives the
assertion.
\end{proof}

We use the indiscernibility argument of Kowalski
\cite[Lemma~2.1]{Kow26}, giving the rank calculation for arbitrary
sets of definition. A formula $\varphi(z,e)$ divides over $A$ if
there is an $A$-indiscernible sequence of parameter tuples starting
with $e$ whose instances of $\varphi$ are $k$-inconsistent for some
finite $k$. Forking over $A$ means implication of a finite disjunction
of formulas dividing over $A$. In the successor clause for Lascar
rank, $U(p)\geq\alpha+1$ means that $p$ has a forking extension of
rank at least $\alpha$.

\begin{lem}\label{lem:rank}
In an $\omega$-stable theory in a countable language, let $V$ be
definable over a countable set $K$ in a saturated homogeneous model
with saturation cardinal greater than $\aleph_1$. Assume that each
set of realizations in $V$ of a complete type over $K$ is infinite,
and that in each such set all ordered tuples of distinct members of
any fixed length have the same type over $K$. Then $U(v/K)=1$ for
every $v\in V$, and $U(v/A)\leq1$ for every $v\in V$ and every small
set $A$ over which $V$ is defined.
\end{lem}

\begin{proof}
Call the realization sets in the statement slices. Every formula
with parameters has finite or cofinite trace on each slice $P$.
Suppose that $\varphi(z,e)$ and its negation both hold at infinitely
many members of $P$. Fix a sequence $(w_j)_{j\in\N}$ of distinct
members of $P$. On any finite portion of this sequence prescribe
any pattern of truth values. Choose distinct members of $P$ with
that pattern for $\varphi(z,e)$. By the hypothesis on tuples and
homogeneity, an automorphism over $K$ takes those members in order
to the prescribed portion of the sequence. Its image of $e$ realizes
the pattern there. By compactness, each subset of $\N$ therefore
gives a consistent choice of instances and negated instances of
$\varphi(w_j,y)$, and these choices extend to continuum many distinct
complete types of $y$ over the countable set of the $w_j$. This
contradicts $\omega$-stability. Countability of types for finite
tuples follows also by induction on their length, fixing a
realization of each type of the prefix and counting types of the
last entry over the enlarged countable set.

Let $A$ be any small set of definition of $V$. We claim that no
formula dividing over $A$ has infinite intersection with $V$.
Otherwise take a witnessing sequence for such a formula and, by
compactness and saturation, extend its finite increasing $A$-types
to an indiscernible sequence indexed by $\omega_1$, with the same
first tuple. Its instances remain $k$-inconsistent. Each instance
meets $V$ infinitely since the parameter tuples have the same
$A$-type and $V$ is $A$-definable. Each intersection is uncountable
by saturation, since a point in it can be required to avoid any
countable list. There are only countably many slices by
$\omega$-stability. Thus every instance meets some slice infinitely,
and hence cofinitely by the first paragraph. Among the uncountably
many instances, some $k$ are cofinite on the same infinite slice.
They have a common realization there, a contradiction.

It follows that every formula forking over $A$ has finite trace on
$V$, even when the dividing formulas in the disjunction use extra
parameters. If an extension over a small set $B'\supseteq A$ of
$\tp(v/A)$ forks over $A$, a finite conjunction of its formulas
implies such a disjunction by compactness. This $B'$-formula has
finite trace on $V$. Since $V$ is defined over $A$, the extension
is algebraic.

A type implying a finite set defined over its base has no forking
extension. In fact, if a dividing instance met the finite set, all
members of a witnessing sequence would meet it by sameness of type
over the base. Some point of the finite set would then belong to
$k$ instances, contrary to $k$-inconsistency. The same exclusion
holds for a finite disjunction of dividing formulas. Thus algebraic
types have rank zero. The successor clause now gives $U(v/A)\leq1$.

Finally, an infinite sequence of distinct members of the slice of
$v$, starting with $v$, is indiscernible over $K$ by hypothesis.
It witnesses that $z=v$ divides over $K$. The extension obtained by
naming $v$ therefore gives $U(v/K)\geq1$, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The set of Definition~\ref{defn:solutions} is definable with finitely
many parameters in $\UU$. Proposition~\ref{prop:downsets} gives
$\RM(V)\geq n$ for every $n$, so $\RM(V)\geq\omega$.

Membership of each $\alpha$ in $S(v)$ is a definable condition over
$K$. Conversely, Corollary~\ref{cor:types} for single points shows
that the active indices determine the complete type over $K$.
Every such type has infinitely many realizations by
Proposition~\ref{prop:downsets}. Corollary~\ref{cor:types} for
tuples gives the indiscernibility hypothesis of Lemma~\ref{lem:rank}
on each realization set. Applying that lemma using $\omega$-stability
from \cite{McG00} gives $U(v/K)=1$ and $U(v/A)\leq1$ for all small
sets of definition $A$. Hence $U(V)=1$.
\end{proof}

\section*{Acknowledgements}

The main result of this paper was obtained with the assistance of the
Danus system, an automated proof-search and verification system.
AI assistance was used to prepare the exposition.

\end{document}